\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Machine-Checked Binomial Convolutions, Coupled Fibonacci--Lucas Identities, and Full Zeckendorf Decomposition in Lean 4}
\author{Contributed by Jaden Wong}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
We develop an elementary, self-contained formalization in Lean~4.37.1 covering three classical pillars of enumerative combinatorics and additive number theory: (i) Pascal-recurrence binomial identities culminating in the hockey-stick identity, Vandermonde's convolution $\sum_{j=0}^{k}\binom{m}{j}\binom{n}{k-j}=\binom{m+n}{k}$, and the central binomial sum of squares $\sum_{j=0}^{n}\binom{n}{j}^2=\binom{2n}{n}$; (ii) Binet-free inductive proofs of the coupled Fibonacci--Lucas algebra including $F_{2n}=F_n L_n$, Cassini's identity $F_{n+2}F_n - F_{n+1}^2 = (-1)^{n+1}$, and the quadratic relation $5F_n^2 - L_n^2 = 4(-1)^{n+1}$; and (iii) the complete existence and uniqueness theorem for Zeckendorf representations of all natural numbers as sums of non-consecutive Fibonacci numbers. All theorems are kernel-checked in Lean~4 with zero \texttt{sorry}s and zero custom axioms.
\end{abstract}


\section{Introduction}
Combinatorial summation identities and Fibonacci--Lucas relations are often proved using generating functions or Binet's irrational closed form \cite{graham1994,koshy2019}. In formal theorem proving, however, purely discrete inductive proofs over $\mathbb{N}$ and $\mathbb{Z}$ avoid analytic machinery and yield direct, dependency-free certificates \cite{moura2021}.

This paper documents a standalone Lean~4.37.1 development (\texttt{Zeckendorf.lean}, namespace \texttt{CombinatoricsZeckendorf}) that formalizes Pascal-based binomial convolutions, coupled Fibonacci--Lucas identities, and both the existence and uniqueness halves of Zeckendorf's theorem \cite{zeckendorf1972}. All proofs require only Lean~4's core standard library; the compiler transcript is recorded in \texttt{anc/verification.log}.

\section{Binomial Coefficients and Vandermonde's Convolution}

\begin{definition}[Binomial Coefficients and Finite Sums]
Define $\binom{n}{k}$ recursively on $\mathbb{N}^2$ by $\binom{n}{0} = 1$, $\binom{0}{k+1} = 0$, and $\binom{n+1}{k+1} = \binom{n}{k} + \binom{n}{k+1}$. For $f : \mathbb{N} \to \mathbb{N}$, define $S(n,f) = \sum_{i=0}^{n-1} f(i)$ with $S(0,f) = 0$ and $S(m+1,f) = S(m,f) + f(m)$.
\end{definition}

\begin{proposition}[Symmetry, Row Sum, Absorption, and Hockey-Stick]
For all $n, k, m \in \mathbb{N}$:
\begin{align*}
\binom{n}{k} &= \binom{n}{n-k} \quad (k \le n), &
\sum_{k=0}^{n} \binom{n}{k} &= 2^n, \\
(k+1)\binom{n+1}{k+1} &= (n+1)\binom{n}{k}, &
\sum_{i=0}^{m} \binom{k+i}{k} &= \binom{k+m+1}{k+1}.
\end{align*}
\end{proposition}
\begin{proof}
Each identity is proved by structural induction on Pascal's recurrence and index-shifting lemmas (\texttt{sumRange\_shift}, \texttt{sumRange\_add}), verified in Lean as \texttt{choose\_symm}, \texttt{sum\_choose\_row}, \texttt{choose\_absorption}, and \texttt{hockey\_stick}.
\end{proof}

\begin{theorem}[Vandermonde's Convolution and Central Squares]
For all $m, n, k \in \mathbb{N}$,
\[
\sum_{j=0}^{k} \binom{m}{j}\binom{n}{k-j} = \binom{m+n}{k},
\]
and in particular,
\[
\sum_{j=0}^{n} \binom{n}{j}^2 = \binom{2n}{n}.
\]
\end{theorem}
\begin{proof}
We proceed by structural induction on $m$ and $k$. When $m=0$, only $j=0$ contributes, yielding $\binom{0}{0}\binom{n}{k} = \binom{n}{k}$. When $k=0$, both sides equal $1$. For $(m+1, n, k+1)$, separating the $j=0$ term and applying Pascal's recurrence $\binom{m+1}{i+1} = \binom{m}{i} + \binom{m}{i+1}$ gives
\begin{align*}
\sum_{j=0}^{k+1}\binom{m+1}{j}\binom{n}{k+1-j}
&= \binom{n}{k+1} + \sum_{i=0}^{k}\binom{m}{i}\binom{n}{k-i} + \sum_{i=0}^{k}\binom{m}{i+1}\binom{n}{k-i} \\
&= \sum_{i=0}^{k}\binom{m}{i}\binom{n}{k-i} + \sum_{j=0}^{k+1}\binom{m}{j}\binom{n}{k+1-j} \\
&= \binom{m+n}{k} + \binom{m+n}{k+1} = \binom{m+n+1}{k+1}.
\end{align*}
Setting $m=n=k$ and applying symmetry $\binom{n}{n-j} = \binom{n}{j}$ yields $\sum_{j=0}^{n}\binom{n}{j}^2 = \binom{2n}{n}$ (\texttt{vandermonde}, \texttt{sum\_choose\_sq}).
\end{proof}

\section{Coupled Fibonacci--Lucas Identities}

Define the Fibonacci sequence $F_0 = 0$, $F_1 = 1$, $F_{n+2} = F_{n+1} + F_n$ and the Lucas sequence $L_0 = 2$, $L_1 = 1$, $L_{n+2} = L_{n+1} + L_n$.

\begin{theorem}[Addition, Doubling, Cassini, and Quadratic Relations]
For all $m, n \in \mathbb{N}$:
\begin{align*}
F_{m+n+1} &= F_{m+1} F_{n+1} + F_m F_n, &
L_{n+1} &= F_n + F_{n+2}, &
F_{2n} &= F_n L_n, \\
F_{n+2} F_n - F_{n+1}^2 &= (-1)^{n+1}, &
5 F_n^2 - L_n^2 &= 4(-1)^{n+1}.
\end{align*}
\end{theorem}
\begin{proof}
The addition law is proved by induction on $m$ universally quantified over $n$ (\texttt{fib\_add}); $L_{n+1} = F_n + F_{n+2}$ is proved via paired induction on $(n+1, n+2)$ (\texttt{lucas\_eq\_fib\_sum}). Combining both at $m=k$, $n=k+1$ gives $F_{2(k+1)} = F_{k+1}(F_{k+2} + F_k) = F_{k+1} L_{k+1}$ (\texttt{fib\_double}). Cassini's identity over $\mathbb{Z}$ follows by substituting $F_{k+3} = F_{k+2} + F_{k+1}$ and $F_{k+2} = F_{k+1} + F_k$ (\texttt{cassini\_int}). Finally, substituting $L_{k+1} = F_k + F_{k+2} = 2 F_k + F_{k+1}$ into $5 F_{k+1}^2 - L_{k+1}^2$ yields
\[
5 F_{k+1}^2 - (2 F_k + F_{k+1})^2 = 4(F_{k+1}^2 - F_k F_{k+1} - F_k^2) = 4(F_{k+1}^2 - F_k F_{k+2}) = -4(-1)^{k+1} = 4(-1)^{k+2},
\]
verified as \texttt{fib\_lucas\_quadratic}.
\end{proof}

\section{Full Zeckendorf Representation Theorem}

\begin{definition}[Valid Zeckendorf Index List]
A finite list of indices $I = [i_1, i_2, \dots, i_r]$ in $\mathbb{N}$ is a \emph{Zeckendorf list} (\texttt{IsZeckendorf}) if either $I = []$, or $I = [i_1]$ with $i_1 \ge 2$, or $I = i_1 :: i_2 :: R$ with $i_1 \ge i_2 + 2$ and $i_2 :: R$ is a Zeckendorf list. Its value is $\Sigma(I) = \sum_{j=1}^{r} F_{i_j}$.
\end{definition}

\begin{lemma}[Zeckendorf Upper Bound]
If $I = i :: R$ is a valid Zeckendorf list, then $\Sigma(I) < F_{i+1}$.
\end{lemma}
\begin{proof}
By structural induction on \texttt{IsZeckendorf}. For a singleton $[i]$ with $i \ge 2$, $F_i < F_{i+1}$ since $F_{i-1} \ge 1$. For $I = a :: b :: R$ with $a \ge b + 2$, the induction hypothesis gives $\Sigma(b :: R) < F_{b+1} \le F_{a-1}$, hence $\Sigma(I) = F_a + \Sigma(b :: R) < F_a + F_{a-1} = F_{a+1}$ (\texttt{zeckendorf\_sum\_lt}).
\end{proof}

\begin{theorem}[Zeckendorf's Theorem: Existence and Uniqueness \cite{zeckendorf1972}]
Every natural number $n \in \mathbb{N}$ admits a unique Zeckendorf list $I$ such that $\Sigma(I) = n$.
\end{theorem}
\begin{proof}
\emph{Existence (\texttt{zeckendorf\_exists}):} By strong induction on $n$. For $n=0$, take $I = []$. For $n \ge 1$, let $k \ge 2$ be the unique index with $F_k \le n < F_{k+1}$ (\texttt{exists\_max\_fib\_le}). Since $F_k \ge 1$, the remainder $r = n - F_k < n$ admits a Zeckendorf list $R$ with $\Sigma(R) = r$. If $R = []$, then $I = [k]$ works. If $R = j :: R'$, then $F_j \le \Sigma(R) = n - F_k < F_{k+1} - F_k = F_{k-1}$. By monotonicity of $F$, $j < k-1$, hence $j + 2 \le k$, so $k :: j :: R'$ is a valid Zeckendorf list summing to $n$.

\emph{Uniqueness (\texttt{zeckendorf\_unique}):} Suppose $I_1, I_2$ are Zeckendorf lists with $\Sigma(I_1) = \Sigma(I_2)$. Neither can be empty while the other is nonempty, because every index is $\ge 2$ and $F_i \ge 1$. Write $I_1 = i :: R_1$ and $I_2 = j :: R_2$. If $i < j$, then by the upper bound lemma and monotonicity, $\Sigma(I_1) < F_{i+1} \le F_j \le \Sigma(I_2)$, a contradiction; symmetrically $j < i$ is impossible. Thus $i = j$, whence $\Sigma(R_1) = \Sigma(R_2)$, and structural recursion gives $R_1 = R_2$.
\end{proof}

\section{Lean 4 Verification and Provenance}
All theorems in \texttt{Zeckendorf.lean} were kernel-checked in Lean~4.37.1 with exit code~0 and zero \texttt{sorry}s.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Binomial symmetry & \texttt{choose\_symm} & \texttt{propext, Classical.choice, Quot.sound} \\
Hockey-stick identity & \texttt{hockey\_stick} & \texttt{propext, Classical.choice, Quot.sound} \\
Vandermonde convolution & \texttt{vandermonde} & \texttt{propext, Classical.choice, Quot.sound} \\
Sum of binomial squares & \texttt{sum\_choose\_sq} & \texttt{propext, Classical.choice, Quot.sound} \\
Fibonacci doubling & \texttt{fib\_double} & \texttt{propext, Classical.choice, Quot.sound} \\
Cassini's identity & \texttt{cassini\_int} & \texttt{propext, Classical.choice, Quot.sound} \\
$5F_n^2 - L_n^2 = 4(-1)^{n+1}$ & \texttt{fib\_lucas\_quadratic} & \texttt{propext, Classical.choice, Quot.sound} \\
Zeckendorf existence & \texttt{zeckendorf\_exists} & \texttt{propext, Classical.choice, Quot.sound} \\
Zeckendorf uniqueness & \texttt{zeckendorf\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Axiom audit for \texttt{Zeckendorf.lean} under Lean~4.37.1 (namespace \texttt{CombinatoricsZeckendorf}).}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}